\documentclass[aps,prd,reprint,amsmath,amssymb,nofootinbib,longbibliography]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{graphicx}
\usepackage{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,63,101}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Rspec}{\mathcal R}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\mathbf 1}

\newcommand{\ee}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\bb}{\mathcal B}
\newcommand{\slt}[1]{\langle #1\rangle}

\newcommand{\code}[1]{\texttt{#1}}
\begin{document}

\title{From quark charges to bounds on the vector spectrum in six-flavor QCD}
\author{Luka Buttigan}
\email{luka.buttigan@outlook.com}
\noaffiliation

\begin{abstract}
A conserved current can count every charge twice and still be conserved.
How can its units be fixed in a theory with only color-singlet
probes? In a specific continuum construction of six-flavor
quantum chromodynamics, six local three-quark operators fix the six
diagonal vector currents. The proof uses correlations at separated
points. It gives the integer charges of all meson bilinears and fixes
the absolute scale of the vector spectrum. Along the short-distance
sequence supplied by the construction, the spectral weight per unit
invariant mass squared tends to the parton value when averaged over
any fixed fractional interval. For the usual electric charges this average approaches five. We also derive upper and lower bounds from finitely many
Euclidean times and prove their optimality under a positive
quadrature condition. An example with exact synthetic data shows
how much information even precise measurements can leave undetermined.
\end{abstract}
\maketitle

\section{What fixes a unit of charge?}\label{sec:intro}

Suppose a current is meant to count up quarks. Its charge should
be one on a source made of an up quark and an anti-down quark.
Now add the same extra charge to every quark and subtract that
amount from every antiquark. Every meson passes the original test.
A source made of three up quarks gives the error away. Its reading
changes by three times the extra charge.

This matters even for the familiar high-energy prediction for the
vector current. In units of the positron charge, three flavors
have charge $2/3$ and three have charge $-1/3$. With three colors,
the parton calculation gives
\begin{equation}
  3\left[3(2/3)^2+3(-1/3)^2\right]=5 .
  \label{eq:five}
\end{equation}
The common shift that mesons miss would change this answer.
Our question is whether the currents in a given construction of
quantum chromodynamics (QCD) have the units needed to make this
calculation meaningful.

We use the massive six-flavor Wilson construction in
Ref.~\cite{proof}. This is a particular mathematical model with
a specified continuum limit. Its short-distance comparison to free
fields allows the basis of local fields to change with distance.
Even if the current in that changing basis gives Eq.~\eqref{eq:five},
an experiment uses the \emph{same} current at every distance. We show
how a charge measurement at one fixed distance removes this ambiguity.

Charge normalization by Ward identities is well established
\cite{Bhattacharya:2005rb,Aoki:2009ri,DallaBrida:2018tpn}.
Bhattacharya \emph{et al.} already explained why the singlet charge
requires a baryonic test \cite{Bhattacharya:2005rb}. Here a baryon
means a local color-singlet source with three quark fields. No
isolated baryon state or measured baryon mass is needed. The task is
to prove that the proposed test works for the continuum fields of
Ref.~\cite{proof}, including possible mixing among all six currents.

What does fixing the charge tell us about the spectrum? A current
can create many states with different masses. Its two-point function
records how strongly it creates them. We count the total weight in a
mass interval, allowing narrow peaks and even discrete lines. This
is the same spectral normalization used for the electromagnetic
$R$ ratio \cite{Bernecker:2011gh}. Identifying the constructed
fields with the experimental electromagnetic current would require
further physical input.

There are two distinct results. Sections~\ref{sec:flux}
and~\ref{sec:high} use the specific QCD construction.
Section~\ref{sec:finite} gives bounds that apply to any conserved
vector current with a positive relativistic spectrum in four
dimensions. Readers interested in the limits of spectral
reconstruction can start there.

\section{Counting quarks with a local current}\label{sec:flux}

\subsection{The measurement}

Place a local source $u$ at the origin and a second source some
distance away. Enclose the first in a small ball. Between that ball
and a slightly larger one, measure the outward flux of the current
(Fig.~\ref{fig:flux}). The second source stays outside. It gives
a nonzero correlation against which to compare the flux.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{flux.pdf}
\caption{A two-dimensional slice of the Euclidean measurement.
Only the shaded shell contributes. Moving it without crossing a source
leaves the reading unchanged. The source at the center represents
one local operator, even when it contains three quarks.
OpenAI Codex wrote the TikZ code for this schematic.}
\label{fig:flux}
\end{figure}

A smooth function $\chi$ is one inside the ball and falls to zero
across the shell. Its negative gradient points out. If $s$ denotes
all the outside insertions, the reading is
\begin{equation}
 F_J(u;s)=-\int\dd^4 y\,\partial_\mu\chi(y)
       \slt{J_\mu(y)\,u(0)\,s}.
 \label{eq:flux}
\end{equation}
Repeated spacetime indices are summed. Conservation implies that
two such shells give the same reading. The difference of their
cutoffs vanishes near every insertion, so integration by parts
meets no singularity.

The stronger statement we need is that \emph{one local field}
can replace the source and its surrounding shell for every choice
of outside insertions. We call this field $\delta_J u$.
For example, if it equals $3u$, the flux is three times the original
correlation, regardless of what else is measured outside.

The construction in Ref.~\cite{proof} contains an estimate for
bringing two fields close together. Applied directly to the flux,
the estimate misses by one power of the radius. The useful step
is to move one derivative onto the current. In four dimensions
the exact identity is
\begin{equation}
 3F_J(u;s)=\int\dd^4y\, y_\nu\partial_\mu\chi(y)
          \slt{\partial_\nu J_\mu(y)\,u(0)\,s}.
 \label{eq:radial}
\end{equation}
On a shell of radius $r$, the factor $y_\nu$ cancels the $1/r$
from the gradient. This leaves the full volume factor $r^4$
required by the estimate. Appendix~\ref{app:flux} proves the
identity and the assertion about all outside insertions.

\subsection{Six readings fix six currents}

We work with currents that carry no flavor themselves and reverse
sign under charge conjugation. At engineering dimension at most
three there are exactly six independent ordinary vector currents
of this kind. All six are conserved. This count follows from the
field content and symmetries of Ref.~\cite{proof}, as shown in
Appendix~\ref{app:units}. Choose any real basis $V_1,\ldots,V_6$ of
these currents. We need to find the right linear combinations.

For each flavor $g$, take the space $\bb_g$ of local sources
containing three quarks of that flavor and no derivatives.
The antisymmetric color contraction and Fermi statistics leave
20 symmetric spin components. Average the charge reading over
those components and divide by three. The resulting matrix is
\begin{equation}
 B_{gh}=\frac{1}{3\cdot20}\tr_{\bb_g}\delta_{V_h}.
 \label{eq:matrix}
\end{equation}
A row chooses the source and a column chooses the current.
To measure a column, pair the 20 sources with their reflected
adjoints. Measure the same pairs with the shell inserted. Solving
the linear system with the original two-point matrix gives the
action of the shell. Reflection positivity and faithfulness make
this system invertible.

There is still a possible failure. Two different currents might
give the same six averaged readings. To exclude it, consider a
short distance $\rho_k$ supplied by the construction. Write the
six comparison currents at this distance as the columns of $V S_k$,
where $V$ is the row of basis currents. The free Dirac propagator
gives unit outward flux on one enclosed quark. The separated
three-point comparison therefore gives
\begin{equation}
             B S_k\ \longrightarrow\ \id .
 \label{eq:BS}
\end{equation}
The calculation uses the same shell in rescaled coordinates and
never takes a product of fields at the same point.

A singular matrix $B$ would make every product on the left
singular. This proves that $B$ is invertible. The fixed currents
are the columns of $J=V B^{-1}$. In the moving basis, the change
to these currents is $(B S_k)^{-1}$, which tends to the identity.
This last observation lets us transfer correlation functions even
when the original field bases are poorly conditioned.

The normalization fixes individual readings too.
For a source $\bar\psi_i\Gamma\psi_j$, with any Dirac matrix
$\Gamma$, the current $J_f$ counts a quark of flavor $f$ as $+1$
and its antiquark as $-1$. Thus
\begin{equation}
 \delta_{J_f}(\bar\psi_i\Gamma\psi_j)
   =(\delta_{fj}-\delta_{fi})\,\bar\psi_i\Gamma\psi_j .
 \label{eq:meson}
\end{equation}
Every spin component of $\bb_g$ has charge $3\delta_{fg}$.
These are identities inside arbitrary separated correlations of
the original continuum ensemble. Appendix~\ref{app:units} explains
why an average suffices for these sources and why the same inference
for higher composite fields would need more work.

\subsection{What a lattice crossing counts}

The same integers have a direct meaning in the Wilson lattice
integral. Follow a quark hopping across a link from $x$ to $y$.
Multiply its hopping term by
$\exp\{\lambda[\chi(x)-\chi(y)]\}$ and the reverse term by the
inverse. Consecutive hops cancel at an intermediate site.
A closed path gives one. An open path remembers only its ends.

More generally, a nonzero Grassmann integral uses equal numbers of
quark and antiquark variables at each site, including the sources.
For one flavor, this leaves exactly $\exp(\lambda n_f)$ if the
enclosed source has net quark number $n_f$. The vacuum factor is
unchanged. Differentiating at zero counts the signed crossings,
including the three endpoints at a baryon. The argument works
before the gauge field is integrated. It also explains the counting
rule on the boundaries of lattice surfaces, a setting with existing
worldline and worldsheet formulations \cite{Marchis:2017oqi}.

The continuum result above agrees with this integrated lattice
test on the stated sources. Convergence of a single lattice link
current to the local field at every separated point is a stronger
claim. That matching problem, as well as the normalization of
flavor-changing and axial currents, remains open here
\cite{review}. In Eq.~\eqref{eq:meson}, the \emph{source} may
change flavor. The measuring current is diagonal throughout.

\section{What the current measures at high energy}\label{sec:high}

Choose real charges $q_f$ and form $J_q=\sum_f q_f J_f$.
Measure the time component twice at the same place, a Euclidean
time $t$ apart. Write this correlation as $G_q(t)$. There is no
spatial integral. The experiment is repeated at shorter times
by replacing $t$ with $\rho_k t$. Removing the known power of
distance gives
\begin{equation}
 g_k(t)=\pi^4\rho_k^6 G_q(\rho_k t)
       \longrightarrow \frac{C_q}{t^6},\qquad
 C_q=3\sum_f q_f^2 .
 \label{eq:g}
\end{equation}
The factor three counts colors. Different flavors do not contract
with one another in the free limit. The calculation uses the usual
position-space vector correlator \cite{Chetyrkin:2010dx} with
the fixed normalization just proved. It holds in every vacuum
with the reconstruction and common comparison of Ref.~\cite{proof},
including its selected vacuum.

\subsection{Which average approaches five?}

Let $s$ be invariant mass squared. Write $\Rspec_q(I)$ for the
spectral weight in an interval $I$ in the usual $R$ units.
When there is a density, this is the area under its graph.
An isolated state can also contribute a finite weight at one point.
Appendix~\ref{app:spec} fixes the convention without assuming a density.

Use $Q_k=1/\rho_k$ as the energy unit. For any fixed $0\leq a<b$
we find
\begin{equation}
 \lim_{k\to\infty}
 \frac{\Rspec_q((a Q_k^2,b Q_k^2])}{(b-a)Q_k^2}=C_q .
 \label{eq:main}
\end{equation}
For instance, take masses between $Q_k$ and $2Q_k$. The width in
mass squared is $3Q_k^2$. The weight divided by this width tends
to five for the charges in Eq.~\eqref{eq:five}. The interval grows
with energy. We have no pointwise prediction at an individual
resonance, and the construction places no bound on gaps between
successive comparison scales.

Why does the time measurement suffice? A short time gives heavy
states more weight than a long time does. Knowing the scaled limit
at every fixed time determines the weight against smooth test
functions. Positivity then bounds a sharp interval between two
smooth approximations. The limiting spectrum has no weight on
the two endpoints, so those bounds agree in the limit. The proof
in Appendix~\ref{app:spec} makes these steps explicit. This is
a Tauberian argument, related to the positive Bessel transforms
studied in Ref.~\cite{Qiao:2017xif}.

\section{What can a finite set of times tell us?}\label{sec:finite}

Even perfect data at a few times can fit very different spectra.
Consider the simple example in Fig.~\ref{fig:weights}. The smooth
spectrum has a constant density of one. A second spectrum puts
all its weight on four lines. They give exactly the same seven
time measurements. Yet their weights up to the marked threshold
are $1$ and approximately $1.855$.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{weights.pdf}
\caption{Two spectra with identical data at $t=2,4,\ldots,14$.
The plot shows accumulated weight up to squared mass $x$.
The jump at $x=1$ counts in the upper bound. The fourth line lies
beyond the plot. These are synthetic data. OpenAI Codex wrote
the TikZ code to plot the computed weights.}
\label{fig:weights}
\end{figure}

\subsection{Bounds without choosing a spectral shape}

Work in fixed dimensionless units. Denote the positive spectral
measure by $\nu$ and the rescaled correlator by $g$.
For Eq.~\eqref{eq:g}, these are
$\nu(I)=Q_k^{-2}\Rspec_q(Q_k^2 I)$ and $g=g_k$.
The contribution of a state at $s$ to a measurement at $t$ is
known from relativistic kinematics. With $K_2$ the modified
Bessel function of the second kind, the measurement is
\begin{align}
 D(t)&=8t^4 g(t)=\int_0^\infty k_t(s)\dd\nu(s),\label{eq:kernel}\\
 k_t(s)&=\tfrac12 t^2 s K_2(t\sqrt{s}),\qquad k_t(0)=1.\nonumber
\end{align}
Imagine an ideal measurement that counts everything up to $x$
and ignores everything above it. Its response is a step function.
A linear combination of the available responses that stays above
this step gives an upper bound. A combination below it gives a
lower bound. Positivity is what makes this work.

For $2m+1$ distinct positive times, choose $m$ distinct positive
masses squared away from $x$. Make both combinations touch the
step at these points with zero slope. At $x$ itself, set the upper
combination to one and the lower to zero. These conditions give
two square linear systems. Appendix~\ref{app:bounds} proves that
the resulting curves stay on the correct side of the step
\emph{everywhere}. No energy grid is needed to check the inequalities.

The bounds are optimal if positive weights on the chosen points
and $x$ reproduce the data exactly. The upper bound counts the
weight at $x$. For the lower bound one can shift that line just
above $x$ and adjust the other lines to keep all measurements
unchanged. This is a version of the Chebyshev--Markov--Stieltjes
inequalities \cite{karlin} for the kernel in Eq.~\eqref{eq:kernel}.

\begin{table}[t]
\caption{Sharp bounds on $\nu([0,1])$ from the first $n$ samples
$t_j=2j$ of $g(t)=t^{-6}$. The exact flat spectrum gives one.
Entries are rounded. The last column gives the larger error
amplification of the two linear bounds.}\label{tab:bounds}
\begin{ruledtabular}
\begin{tabular}{rccc}
Times & Infimum & Maximum & Amplification\\
\hline
7  &0.4470&1.8546&$3.54\times10^2$\\
15 &0.6479&1.4610&$1.42\times10^7$\\
23 &0.7399&1.3162&$2.37\times10^{12}$\\
31 &0.7933&1.2411&$7.03\times10^{17}$
\end{tabular}
\end{ruledtabular}
\end{table}

\subsection{The cost of precision}

Table~\ref{tab:bounds} gives the best possible bounds for the
specified exact inputs among positive measures. The example
uses the limiting shape divided by $C_q$. It contains no simulation
or experimental data. A narrower interval comes at a cost.
For a bound $\sum_j c_j D(t_j)$, independent errors bounded by
a fraction $\eta$ of each nominal reading can change the result
by at most $\eta\sum_j|c_j|D(t_j)$. For 15 times even a relative
error of $10^{-8}$ allows a change as large as $0.14$ in the
more sensitive bound. Optimality for exact data gives no guarantee
of stability for noisy data.

Lattice calculations often target a deliberately smoothed spectrum
\cite{Hansen:2019idp,ETMC:2022,Wang:2026kol}. Methods based on
duality, moments and changes of kernel provide bounds for such
observables \cite{Lawrence:2024hjm,Abbott:2025snz,Jay:2026qoh}.
Here the target has a sharp edge. The explicit construction gives
both the ambiguity in that target and the sensitivity of the bounds
to errors in this particular time correlator.

\section{Conclusion}

A three-quark charge test fixes the common shift that every meson
misses. In the construction studied here it also removes the
dependence of the short-distance vector coefficient on the choice
of field basis. The familiar value five follows for a specified
average. The finite-data example shows why much stronger claims
about individual peaks would require more information.
These results do not establish confinement, a mass gap or a
continuum string dual of QCD.

\section*{Methods and verification}
The analysis uses the archived proof in Ref.~\cite{proof}.
OpenAI Codex (GPT-6) assisted in developing the arguments, tracing
the source, writing Lean and Python code and running the checks.
Lean and Nanoda checked the retained flux statement and separate
matrix lemmas. The field classification, physical identification of
the flux readings and spectral arguments are analytical proofs.
Arb ball arithmetic \cite{arb} checks the numerical enclosures.
Appendix~\ref{app:checks} gives the scope of each check.

\section*{Data availability}
All inputs for the synthetic example are specified in
Table~\ref{tab:bounds}. The upstream proof is public \cite{proof}.
The verification files have a reserved Zenodo identifier
\texttt{10.5281/zenodo.25365987}. The record is a private draft.

\section*{Funding}
This work received no external funding.
\section*{Conflicts of interest}
The author declares no conflicts of interest.
\section*{AI use disclosure}
The author directed the study of the relation between quark
counting and continuum observables and requested explicit physical
examples. OpenAI Codex (GPT-6) assisted with the mathematical
reasoning, literature search, code, checks, figures and drafting.
The author checked the full manuscript and directed revisions
to explain the physical meaning of the equations in the main
text and place the longer proofs in the appendices.

\appendix
\section{Why the flux defines a field}\label{app:flux}

\subsection{Input and quantifiers}

We use the witnesses constructed in the proof of
\code{YM.Massive.interacting\_six} \cite{proof}. For every tolerance
$\epsilon>0$ the construction works at all sufficiently large
reference inverse coupling parameters $\beta$. Fix one such
construction throughout. The six fitted masses are positive and
distinct. They are not freely prescribed. The draft assessment in
Ref.~\cite{review} explains limitations of the physical interpretation.
Our input is the formal construction itself.

We spell out the properties used here to distinguish them from
general expectations about QCD. In the directory
\code{proof/YM/Massive/Target}, the files \code{Euclidean},
\code{Physics} and \code{Wightman} specify the following objects.
The ensemble of continuum correlations $S$ has increasing
finite-dimensional spaces $W_d$ of fields of engineering dimension
at most $d/2$. Every field belongs to some $W_d$. A derivative
raises the index by at most two. Correlations are smooth away from
coincident points. The ensemble has full Euclidean symmetry,
charge conjugation $C$, the six flavor phases and the
antilinear reflected adjoint $\Theta$.

A nonzero field has a strictly positive reflected two-point
pairing at every positive time separation. Indeed the pairing is
nonnegative by reflection positivity and positive somewhere by
faithfulness. Cauchy--Schwarz bounds the square of its midpoint
value by the product of its two endpoint values. A zero would
therefore propagate first to all separations above half that
separation and then to every positive separation.

The comparison in \code{Bases.Content} and \code{Bases.Comparison}
uses isomorphisms $X_{k,d}$ from the free symbols $V_d$ to $W_d$.
The symbols are color-invariant polynomials in the free fields and
their derivatives, modulo the linear Maxwell and massless Dirac
equations. The maps preserve the stated symmetries and adjoints.
For fixed input symbols, correlations of their images at $\rho_k x_i$
converge to free Wick correlations at $x_i$, with all derivatives
in the $x_i$, uniformly on compact sets of separated configurations.
Different slots may use different $d$. The radii $\rho_k$ tend to
zero. The same comparison holds in each phase. We use the ensemble
for the charge identities and a reconstructed phase for the
spectral interpretation.

\subsection{The estimate from inside the proof}

Write $[w]_s$ for the reading of a field at zero against an
outside word $s$ at distinct nonzero positions. Fix $d\geq8$.
For any finite relation $\sum_j c_j[w]_{s_j}=0$ valid on $W_d$,
any even $v\in W_8$ and any $u\in W_d$, the extra estimate is
\begin{equation}
 \sup_{r_i\leq |y|\leq2r_i}
 \left|r_i^4\sum_j c_j[v(y),u]_{s_j}\right|\longrightarrow0
 \label{eq:small}
\end{equation}
along positive radii $r_i\to0$. These radii need not be $\rho_k$.

This estimate is retained from the proof, beyond the final
existence statement. In \code{YM/Mistral/Tails}, the estimate
\code{Orb.born} supplies a replacement field in the same dimension
range for the scaled pair. The starting family is supplied by
\code{JuneP.Saga} in \code{YM/Mistral/Aster}. Lift the fields to
point labels and split $u$ by parity. For each part, a single
test budget covers the finite list of outside words by
\code{Patrol.funding} in \code{YM/Mistral/Hut}. At each $y$ the
replacement is common to the list. Its contribution cancels by
the relation. The remaining bound is a factor tending to zero
times a fixed finite sum of the absolute coefficients and test
norm products. This gives Eq.~\eqref{eq:small} without integrating
a choice of replacements. The accompanying proof modules keep this
estimate for the very same witnesses as the original conclusion.

\subsection{Removing the shell}

For an even conserved current in $W_6$, integrate the right side
of Eq.~\eqref{eq:radial} by parts in $y_\nu$. In the summed
expression the derivative of $y_\nu\partial_\mu\chi$ gives
$3\partial_\mu\chi+\partial_\mu(y\cdot\nabla\chi)$.
The second term integrates to zero by conservation since
$y\cdot\nabla\chi$ vanishes near each insertion. This proves
Eq.~\eqref{eq:radial}, including its sign.

Use $\chi(y)=\chi_0(y/r_i)$ with gradient supported on the
rescaled unit shell. Each $\partial_\nu J_\mu$ is even and belongs
to $W_8$. After $y=r_i z$, Eq.~\eqref{eq:small} bounds the
combined integral by a quantity tending to zero times a fixed
integral of $|z_\nu\partial_\mu\chi_0|$. Each flux is independent
of $i$ once the shell fits. Thus $\sum_j c_j F_J(u;s_j)=0$
exactly.

The flux respects every linear relation among the tests on
$W_d$. Those tests span the dual by the strictly positive pairing.
Finite-dimensional duality gives a unique field $\delta_J u\in W_d$
with these readings. Uniqueness gives linearity, agreement on
overlapping spaces and covariance. Moving the source slightly with
the cutoff fixed and differentiating under the separated integral
shows that $\delta_J$ commutes with derivatives. The flux on the
identity vanishes by conservation through the empty ball.

\section{Why the averaged charges suffice}\label{app:units}

\subsection{Field content and conservation}

At dimension three the only neutral polar vectors are the six
diagonal bilinears with vector Dirac matrix. There is no linear
color-invariant curvature. The 16 Clifford products, labeled by
subsets of the four axes, have distinct signs under independent
axis flips. The singleton subsets select the polar components.
The axial vector has a different reflection sign. Axis permutations
tie together the four components of each vector. These statements
hold in $W_6$ by the equivariant free comparison. One can choose
the six point images of $-\bar\psi_f\gamma_\mu\psi_f$ as a basis.
At this dimension the raw invariant labels have no free equation
relations, so the surjective point map is an isomorphism. Its
signed-axis symmetry suffices since the comparison identifies
the entire singleton subspace with six polar copies.

The divergence would be a neutral, ordinary, $C$-odd scalar in
$W_8$. The unit, scalar bilinears and quadratic curvature scalars
are $C$-even. A single curvature or its derivative has no color
trace. The two scalar contractions of a derivative with a vector
bilinear vanish by the free slash equations in the reference
quotient. This exhausts the possibilities. The absent representation
forces conservation in $W_8$. The free equations were used only
to count representations.

\subsection{Keeping bilinears within their dimension range}

Appendix~\ref{app:flux} gives preservation of $W_8$ and $W_9$.
For $W_6$ we use
\begin{equation}
  W_6=\{w\in W_8:\partial_4 w\in W_8\}.
 \label{eq:level}
\end{equation}
Here 4 denotes Euclidean time. The forward inclusion is immediate.
Pull the space on the right back by $X_{k,8}$. Choose orthonormal
bases in a fixed auxiliary norm and pass to a subsequence on which
the columns have independent limits. For a column $x_k\to x$ put
$y_k=X_{k,8}^{-1}\rho_k\partial_4 X_{k,8}x_k$.

Its reflected norm at physical separation $\rho_k$ in this frame
is bounded. It is the second derivative in the scaled separation
of the reflected pairing for $x_k$, evaluated at one. Translation
and the sign reversal of a reflected time derivative give the
positive sign. The Gram matrix converges to a positive definite
one, so $y_k$ is bounded. Pass to a limit $y$. At any fixed
scaled separation $t>0$ the free pairing of $y$ equals the second
derivative of that of $x$. A free symbol of top dimension $\Delta$
has leading reflected pairing $c\,t^{-2\Delta}$ as $t\downarrow0$,
with $c>0$ by detection of its top homogeneous component. Mixed
lower grades have smaller powers. Since $y$ has dimension at most
four, $\Delta>3$ is impossible. The limiting columns belong to
$V_6$, proving Eq.~\eqref{eq:level} by dimension. Commutation with
$\partial_4$ now gives preservation of $W_6$.

\subsection{The unit test and the change of basis}

For the free current $j^0_{f,\mu}=-{:}\bar\psi_f\gamma_\mu\psi_f{:}$
the propagator is $D(y)=\gamma\cdot y/(2\pi^2|y|^4)$.
On the unit sphere $D(n)\gamma\cdot n=\id/(2\pi^2)$ and the
area is $2\pi^2$. The minus sign of the current cancels the
Grassmann crossing for an enclosed column. An enclosed bar gives
the opposite sign. A contraction to two outside endpoints has zero
flux by conservation in the ball. A contraction to two inside
endpoints has zero flux by expanding the sphere to infinity, where
the two propagators decay as $|y|^{-6}$. For a line crossing the
sphere, shrinking it onto the inside endpoint leaves the original
propagator with the stated sign. Thus the free flux counts the
net number of quarks of flavor $f$.

The moving currents used in Eq.~\eqref{eq:BS} are
$j_{f,k}=\rho_k^{-3} X_{k,6}j_f^0$.
In a fixed flavor sector of $V_d$ with integer charges $n_f$,
for $d=6,9$, we have
\begin{equation}
 X_{k,d}^{-1}\delta_{j_{f,k}}X_{k,d}\longrightarrow n_f\id .
 \label{eq:matrixlimit}
\end{equation}
Pair each column with the reflected basis at distance $\rho_k$.
Take a shell of outer radius $\rho_k/2$. The volume, gradient
and current contribute $\rho_k^4,\rho_k^{-1},\rho_k^{-3}$,
respectively. They cancel. The integrands now converge uniformly
on a fixed separated shell. The pairing matrices converge to
invertible free matrices. Solving these systems proves
Eq.~\eqref{eq:matrixlimit}. The preceding Wick argument extends
to derivative endpoints by moving them before differentiating
with the shell fixed.

For real polar currents, $\Theta J_4=J_4$ and
$\Theta J_i=-J_i$ for spatial $i$, by the ordered Dirac adjoint.
Reflecting the flux gives $\Theta\delta_J=-\delta_J\Theta$.
Charge conjugation has the same minus sign. Hence the antilinear
map $C\Theta$ preserves $\bb_g$ and commutes with its flux, proving
reality of the trace. Taking traces in Eq.~\eqref{eq:matrixlimit}
on the charge $3e_g$ blocks gives Eq.~\eqref{eq:BS}.
For all large $k$, $J=j_k(BS_k)^{-1}$, so the same limit holds
for the fixed $J$. This argument uses no bound on $X_{k,d}^{-1}$.

A fixed operator with this moving limit has only the eigenvalue
$n_f$ on the sector, by its characteristic polynomial. Each
multiplicity-one irreducible representation therefore has scalar
action. For $\bb_g$ the alternating color tensor leaves
$\operatorname{Sym}^3(\mathbb C^4)$, whose proper spin components
are $(3/2,0),(1,1/2),(1/2,1),(0,3/2)$, each once. For $i\ne j$
in $W_6$ the flavor weight selects one ordered bilinear pair and
each Clifford flip character occurs once. For neutral bilinears
each flip character has a single $C$ sign across the six flavors,
including the unit in the scalar sector. Anticommutation with $C$
forces zero action there. This proves Eq.~\eqref{eq:meson}.
A general repeated representation could still have a nilpotent
part. For example, conjugating a Jordan block by
$\operatorname{diag}(k,1)$ can send its upper entry to zero.

Finally the free contraction at time $t$ gives
$3\delta_{fg}\tr(\id)/(4\pi^4 t^6)$, with Dirac trace four.
Both current slots transform by the matrix tending to the identity
above. This proves Eq.~\eqref{eq:g} using the common two-point
comparison in the reconstructed phase.

\section{From Euclidean times to a mass interval}\label{app:spec}

Use the positive vector spectral representation
\cite{Bernecker:2011gh,Karateev:2020axc} with metric $(+---)$.
The time component is Hermitian. The Euclidean spatial components
acquire a factor $-\ii$ in the conserved Minkowski vector in the
derivative convention of Ref.~\cite{proof}. The translation spectrum
is forward. The positive matrix measure of the current acting on
the vacuum is transverse by conservation. On a massive orbit,
rotations in the rest frame force a scalar spatial block and the
time row vanishes. Transport gives the tensor
$p_\mu p_\nu-g_{\mu\nu}s$ times a positive measure $\dd\sigma(s)$
and the orbit measure $\dd^3p/[(2\pi)^3 2E_s]$, where
$E_s=\sqrt{|\mathbf p|^2+s}$. On the nonzero null orbit, invariance
under the null rotations leaves just $p_\mu p_\nu$ in the transverse
tensor. This allows a nonnegative atom at zero. There is no vacuum
atom at four-momentum zero by vacuum uniqueness and vector covariance.
The scalar measure is locally finite even at zero, as one sees
by restricting the time component to a bounded momentum annulus
away from zero.

For clarity, the Euclidean transform follows also from reflection
positivity. The one-current vectors prepared at positive time
$u$ have positive joint energy-momentum measures $\mu_u$.
Positive time shifts form a symmetric contraction semigroup
on these vectors. Indeed the squared norm of any finite sum
translated together is log-convex by reflection positivity and
bounded for increasing time by the separated correlation bounds.
It is therefore nonincreasing. Continuity follows from smoothness.
Spatial shifts are commuting unitaries. Thus
$\ee^{2uE}\mu_u$ is independent of $u$ and its Laplace--Fourier
transform is the separated correlator. The short-time polynomial
bound controls its growth in energy. Continuation in ordered times
and the tempered boundary condition in \code{Continuation.Produces}
identify its real-time transform with the reconstructed two-point
distribution. This identifies the positive measure above and
excludes an arbitrary Euclidean contact prescription.

With $\dd\Rspec_q=12\pi^2\dd\sigma$, the time-time tensor entry is
$|\mathbf p|^2$. Radial momentum integration and rescaling give
\begin{align}
 g_k(t)&=\int_0^\infty \ee^{-tE}\dd M_k(E),\label{eq:laplace}\\
 \dd M_k(E)&=\frac{\dd E}{48}\int_0^\infty
             (E^2-s)_+^{3/2}\dd\nu_k(s),\nonumber
\end{align}
where $\nu_k(I)=Q_k^{-2}\Rspec_q(Q_k^2 I)$ and $u_+=\max(u,0)$.
In fact the radial factor before rescaling is
$|\mathbf p|^4\dd|\mathbf p|/(4\pi^2 E_s)$.
Integrating in $E$ first gives Eq.~\eqref{eq:kernel} by the
integral representation of $K_2$. A constant density $C_q$ gives
$\dd M_*=C_q E^5\dd E/120$ and $g_*(t)=C_q/t^6$, checking all
normalizations.

We give a direct inversion for intervals. Push the finite measure
$\ee^{-E}\dd M_k$ to $z=\ee^{-E}$ in $[0,1]$. Its moments of
orders $j\geq0$ are $g_k(j+1)$. By Eq.~\eqref{eq:g} they converge
to the corresponding moments for $M_*$. Polynomial approximation
on $[0,1]$ and bounded total masses give weak convergence there.
Consequently $M_k$ converges against continuous compactly supported
functions of $E$.

To undo the momentum integral, define
$P_k(x)=\int (x-s)_+^3\dd\nu_k(s)$. Direct integration gives
\begin{equation}
 P_k(x)=\frac{1536}{\pi}
 \int E\sqrt{(x-E^2)_+}\dd M_k(E)\ \longrightarrow\ C_q x^4/4
 \label{eq:abel}
\end{equation}
for $x\geq0$. The coefficient follows by putting $v=E^2$ and using
$\int_0^1 u^{3/2}(1-u)^{1/2}\dd u=\pi/16$.
The test on the right is continuous even at the edge.

Let $\Delta_h P(x)=P(x+h)-P(x)$. The third forward difference
of $(x-s)_+^3$ divided by $6h^3$ is the average of
$\id_{s<x+v_1+v_2+v_3}$ over $[0,h]^3$. For $x>3h>0$ this gives
\begin{equation}
 \frac{\Delta_h^3P_k(x-3h)}{6h^3}
 \leq \nu_k([0,x])\leq\frac{\Delta_h^3P_k(x)}{6h^3}.
\end{equation}
The limits of the bounds are $C_q(x-3h/2)$ and $C_q(x+3h/2)$.
Send $h$ to zero. Monotonicity then gives zero limiting weight
at the origin. Subtracting the cumulative limits proves
Eq.~\eqref{eq:main}. No regularity of a spectral density was used.

\section{How to certify the finite bounds}\label{app:bounds}

\subsection{The sign between interpolation points}

Let $n=2m+1$. Every nonzero linear combination of the $n$ kernels
in Eq.~\eqref{eq:kernel} has at most $n-1$ positive zeros counted
with multiplicity. The same holds for their derivatives. To see
this, set $a=t^2/4$ and use
\begin{equation}
 k_t(s)=a^2\int_0^\infty u^{-3}\ee^{-a/u-su}\dd u .
\end{equation}
Differentiation adds $-u$. In either case the function transformed
against $\ee^{-su}$ changes sign at most $n-1$ times. Indeed, in
$1/u$ the variable part is a sum of $n$ distinct exponentials.
Dividing by one of them and differentiating proves the zero count
by induction and Rolle's theorem.

A Laplace transform cannot have more positive zeros than the
number of sign changes of this integrand. If a sign change occurs
at $u_0$, applying $\partial_s+u_0$ multiplies the integrand by
$u_0-u$ and removes that sign change. The transformed function
loses at most one zero by Rolle's theorem applied after multiplication
by $\ee^{u_0s}$. Iteration reduces to an integrand of one sign.
All derivatives here converge for $s>0$.

The zero count proves invertibility of each interpolation system,
since a homogeneous solution would have $2m+1$ zeros. To see the
sign, include the threshold among the unit-height contacts for the
upper curve and among the zero-height contacts for the lower.
The derivative vanishes at each of the $m$ tangencies, between
consecutive equal heights, and once after the last zero-height
contact if present, since the curve decays to zero. These account
for $2m$ distinct zeros. They are simple and exhaust the allowance.
Between the last unit height and the first zero height the curve
decreases. The upper curve thus has minima at its tangencies and
the lower has maxima. If the upper has no zero-height contact it
decreases from the threshold to zero. If the lower has no
unit-height contact it is identically zero. Continuity includes
$s=0$. This proves both inequalities globally.

\subsection{Sharpness and numerical verification}\label{app:checks}

Suppose the $n$ measured values are reproduced by positive weights
on the $m$ tangencies and the threshold. This discrete measure
attains the upper bound. Keep the data fixed and vary the threshold
atom's position as a parameter. The Jacobian in the $m+1$ weights
and the other $m$ positions is the transposed interpolation matrix
with nonzero weight factors on the derivative columns. It is
invertible. By the implicit function theorem the other parameters
adjust continuously, keeping weights positive. Moving the atom
just to the right approaches the lower bound. This proves sharpness
over all positive measures fitting the data.

For Table~\ref{tab:bounds} the exact inputs are $D(2j)=2/j^2$.
The code solves the moment equations with positions parametrized
by $\sqrt{s}$ and one fixed at one. For each approximate solution
$z$, let $F$ be the vector of moment residuals and $A$ a numerical
inverse of its Jacobian. Using ball arithmetic the code verifies
on a closed box of radius $r=2^{-370}$ in the maximum norm that
\begin{equation}
 \|AF(z)\|_\infty+r\sup_{\rm box}\|\id-AF'\|_\infty<r .
\end{equation}
The map $v\mapsto v-AF(v)$ is a contraction of the box into
itself and $A$ is invertible. This proves existence with ordered
positions and positive weights. Interval solves enclose both
linear bounds and the error factors. For seven samples the four
values of $\sqrt{s}$ are approximately $0.157,0.467,1,2.077$.
The first two weights sum to $0.4470$. The third adds $1.4076$.

The formal calculation retains Eq.~\eqref{eq:small} and the
existence and uniqueness of the integrated actions for $d\geq8$
in \code{YM.Massive.six\_with\_flux}. Its projection gives the
original goal. Separate Lean lemmas prove the matrix implications
of Eq.~\eqref{eq:BS} and the arithmetic in Eq.~\eqref{eq:five}.
The local replay covered 14 modules. Nanoda checked 166\,723
declarations including upstream dependencies. The independent
scripts also test the free sphere calculation and differentiated
Wilson hopping on a square. Neither the formal count nor those
examples certify the whole paper.

\bibliographystyle{apsrev4-2}
\bibliography{references}
\end{document}